\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor,fancyhdr,cite}
\usepackage[unicode,colorlinks=true]{hyperref}
\definecolor{ink}{HTML}{183E57}
\definecolor{sea}{HTML}{00635D}
\hypersetup{linkcolor=ink,citecolor=sea,urlcolor=sea,pdfauthor={Erika Bene and Tamás Vértesi},
pdftitle={Single-copy Bell nonlocality of NPT bound entangled states with zero distillable secret key in local dimension five},
pdfkeywords={Bell nonlocality, NPT bound entanglement, distillable key, PPT channels}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\C}{\mathbb C}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\swap}{\mathsf F}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\one}{\mathbf 1}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\pr}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\cI}{\mathcal I}
\newcommand{\Z}{\mathcal G_{\mathrm{cert}}}
\newcommand{\KD}{K_{\mathrm D}}
\newcommand{\ED}{E_{\mathrm D}}
\newcommand{\dcp}{d_{\mathrm{CP}}}
\newcommand{\dtp}{d_{\mathrm{TP}}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cS}{\mathcal S}
\newcommand{\cC}{\mathcal C}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\zen}[1]{\href{https://doi.org/10.5281/zenodo.#1}{Zenodo, doi:10.5281/zenodo.#1}}
\newcommand{\seone}{\href{https://openquantumproblems.com/new-problems\#SE1}{SE1}}
\newcommand{\petwo}{\href{https://openquantumproblems.com/np/PE2}{PE2}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{17}{20}\selectfont\bfseries Single-copy Bell nonlocality of NPT\\[2pt]
bound entangled states with zero distillable secret key\\[2pt]
in local dimension five\par}
\vspace{10pt}
{\large Erika Bene and Tam\'as V\'ertesi\par}
\vspace{4pt}
{\small HUN-REN Institute for Nuclear Research, PO Box 51, H-4001 Debrecen, Hungary\\
\href{mailto:bene.erika@atomki.hu}{\texttt{bene.erika@atomki.hu}}\qquad
\href{mailto:tvertesi@atomki.hu}{\texttt{tvertesi@atomki.hu}}}
\end{center}
\begin{abstract}
We construct full-rank bound entangled states of two five-level systems that violate a Bell inequality on a single copy without postselection. These states have a negative partial transpose (NPT), yet no secret key can be distilled from arbitrarily many copies by local operations and two-way public communication. Our starting point is a rank-20 state with positive partial transpose (PPT) that already violates the inequality. Adding a filtered Werner state makes one eigenvalue of the partial transpose negative while reducing the Bell violation. A common certificate ensures that the mixture still has zero distillable key. These properties persist on an open set of states and yield a relatively open set of nonlocal correlations with zero device-independent key.

We also give two pairs of PPT channels whose compositions are not antidegradable. The successive dimensions are $5\to10\to5$ and $6\to6\to6$. In each case, a single use of the composite channel preserves enough entanglement to violate a Bell inequality, even though its two-way secret-key capacity vanishes. This gives $4\le d_{\mathrm{CP}}\le6$ for the smallest common dimension in which two PPT maps can preserve entanglement under composition.
\end{abstract}

{\small\noindent\textit{Keywords.} Bell nonlocality, NPT bound entanglement, distillable secret key, PPT channels, PPT-squared conjecture.\par
\par}

\section{Introduction}

A Bell violation~\cite{Bell,Brunner} rules out a local hidden-variable model for the observed correlations. Does it guarantee that Alice and Bob can distil secret key from their shared state? They may store arbitrarily many copies, perform joint operations within each laboratory and communicate over an authenticated public channel in both directions. Eve holds a purification. Even under these conditions the optimal key rate can be zero.

Problem \seone{} in the \emph{Open Quantum Problems} catalogue~\cite{SE1} asks for an explicit state that exhibits this separation. Let $\KD$ denote the distillable secret key in the model just described, $\ED$ the two-way distillable entanglement and $\Gamma$ partial transposition on Bob's system.

\begin{theorem}\label{th:main}
There exist states on $\C^5\otimes\C^5$ with the following properties.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item A rank-20 state $\sigma$ has positive partial transpose \textup{(PPT)}, violates a Bell inequality and satisfies $\KD(\sigma)=0$.
\item Mixing $\sigma$ with a locally filtered Werner state gives a full-rank state $\rho_t$ with negative partial transpose \textup{(NPT)}. For both values of $t$ in Eq.~\eqref{eq:choices},
\begin{equation}
 \lambda_{\min}(\rho_t^\Gamma)<0,\qquad
 \ED(\rho_t)=\KD(\rho_t)=0,\qquad
 \cI_5(\rho_t)>0 .
 \label{eq:result}
\end{equation}
\end{enumerate}
The same projective measurements violate $\cI_5\le0$ in Eq.~\eqref{eq:Bell} in both parts. Alice has five binary settings. Bob chooses between a binary and a five-outcome measurement. The test uses one copy without communication or postselection. The states $\sigma$, $\rho_{t_1}$, $\rho_{t_2}$ and all measurement projectors have rational entries.
\end{theorem}

To our knowledge, this is the first explicit example in local dimension five of an NPT bound entangled state that violates a Bell inequality on a single copy. The state has full rank and zero distillable secret key.

The two components play different roles. The PPT state supplies the Bell violation, while the Werner contribution introduces a negative eigenvalue in the partial transpose. The first choice of $t$ retains over $99\%$ of the PPT score. The second nearly maximizes the amount of white noise that preserves both strict inequalities when only $t$ varies.

A second question concerns the fate of entanglement when a quantum system passes through two successive PPT channels. Can the environment of the composite channel always simulate its output? The following theorem gives two counterexamples. Here $M_d$ denotes the complex $d\times d$ matrices, and a PPT channel is a trace-preserving completely positive map whose Choi matrix is PPT.

\begin{theorem}\label{th:channels}
There are two pairs of PPT channels with the following dimensions.
\begin{equation}
 M_5\xrightarrow{\widehat\Phi}M_{10}\xrightarrow{\widehat\Psi}M_5,
 \qquad
 M_6\xrightarrow{\widehat\Phi}M_6\xrightarrow{\widehat\Psi}M_6 .
 \label{eq:pairs}
\end{equation}
For each pair there is a pure input entangled with a reference such that the reference and the output of $\widehat\Psi\circ\widehat\Phi$ violate a Bell inequality after one use. The Bell test uses just two settings on the output. In particular, neither composition is antidegradable.
\end{theorem}

The first pair comes from the PPT component of Theorem~\ref{th:main} and has five-dimensional endpoints. The second keeps the intermediate system small as well. It gives
\begin{equation}
 \boxed{4\le\dcp\le6},
 \label{eq:bounds}
\end{equation}
where $\dcp$ is the smallest $d$ for which two PPT maps on $M_d$ can preserve entanglement under composition. Section~\ref{sec:six} proves Theorem~\ref{th:channels} and explains the distinction between this minimum and the one for the square of a single channel.

\subsection{Relation to previous work}\label{sec:related}

D\"ur exhibited multipartite bound entangled states that violate a Bell inequality when all parties remain separated~\cite{Dur}. In his closing paragraph he asked whether bipartite bound entangled states admit local models, explicitly including both PPT and NPT states. V\'ertesi and Brunner answered the PPT part by finding a Bell violation on two qutrits~\cite{VB}, thereby disproving the conjecture of Peres~\cite{Peres}. Further families appeared in Refs.~\cite{YuOh,PV}, and Singh and Banik related the two-qutrit state to the complement of an unextendible product basis by invertible local filters~\cite{SB}. Theorem~\ref{th:main} gives an explicit low-dimensional answer to the NPT part of D\"ur's question.

Although PPT states cannot be distilled into singlets~\cite{HHH}, some of them yield secret key~\cite{HHHO,Private}. The revised Peres conjecture asks whether bound entanglement can supply a key in a device-independent protocol~\cite{AFL}. For instance, the protocol of Ref.~\cite{Vertesi} gives a positive rate from a PPT state against sequential quantum strategies. An earlier separation of Bell violation from key distillation involved four spatially separated parties~\cite{AH}. In the opposite direction, every exact bipartite private state is Bell nonlocal~\cite{ACPA}.

A pair of devices may give Bell-nonlocal correlations from which no secret key can be distilled, even though the state inside the devices is distillable. If Alice and Bob can only choose inputs and read outputs, they cannot replace the measurements implemented by the devices. With direct access to their shares of the state, they can choose new measurements and process many copies jointly within each laboratory. For the states in Theorem~\ref{th:main}, even this additional freedom yields zero key when the parties share only copies of the given state.

Farkas \emph{et al.}~\cite{Farkas} demonstrated limitations of standard device-independent key distribution protocols. Zhang and Chen~\cite{ZhangKey} report correlations that violate the Clauser--Horne--Shimony--Holt (CHSH) inequality yet yield no key, even with private adaptive inputs and two-way public discussion on independent uses of the devices. Their fixed individual attack admits a quantum realization, so it rules out a positive rate guaranteed against quantum adversaries. Every state realizing those correlations is distillable because it violates CHSH~\cite{Masanes}. Section~\ref{sec:di} explains how a zero-key realization constrains the device-independent key of the observed correlations.

The proof of zero key uses recent work on both types of partial transpose. OpenAI constructed a PPT entangled state with zero distillable key in local dimension ten~\cite{OpenAI}. Faisal gave certificates for NPT bound entanglement in every local dimension at least three~\cite{Faisal}. These certificates also rule out key distillation~\cite{Faisal,Gao,Blakaj}. Blakaj \emph{et al.} identified a convex family that is stable under tensor products and separable operations~\cite{Blakaj}, which lets us combine the two ingredients of our construction. Johnston and Lovitz gave NPT examples that retain zero key under every global unitary~\cite{JL}. Jung subsequently sharpened the sufficient spectral conditions for this property~\cite{Jung}.

Collective measurements on several copies provide another route to nonlocality. Every distillable state violates a Bell inequality on some finite number of copies~\cite{Barizien,ZWC}, while certain bound entangled states even allow perfect play in nonlocal games~\cite{Huff,Petkov}. Using a criterion of Huff~\cite{Huff}, Kuprel~\cite[Proposition~9.9(1)]{Kuprel} gives a $6\times10$ PPT state $\xi$ from a composition of two PPT maps. A finite power $\xi^{\otimes m}$ wins a game perfectly although no classical strategy does.

In unrestricted dimension these results already imply the existence of an NPT example. Indeed, take $\xi^{\otimes m}\otimes V$, where $V$ is the five-dimensional NPT Werner state in Eq.~\eqref{eq:werner}. Lemma~\ref{lem:cert} below gives zero key for the product. Its partial transpose has a negative eigenvalue, and the players can ignore the Werner registers when playing the game. A sufficiently small admixture of white noise gives full rank while preserving both strict inequalities and zero key. Theorem~\ref{th:main} achieves the separation directly in dimension five, without a separate register or a collective Bell measurement on a large block.

\section{Bell test and zero-key criterion}\label{sec:tools}

\subsection{The Bell test}

Let $A_i$ be Alice's yes effect for setting $i=1,\ldots,d$. Bob chooses between a measurement with effects $B_1,\ldots,B_d$ and a binary measurement with yes effect $P$. Write $p_\tau(A,B)=\tr[(A\otimes B)\tau]$ and $p_\tau(B)=p_\tau(I,B)$. We extend this notation linearly to unnormalized operators. We use the Pironio inequality in the form of Yu and Oh~\cite{Pironio,YuOh}, equivalently Eq.~(1) of Ref.~\cite{PV},
\begin{equation}
 \cI_d(\tau)=\sum_{i=1}^{d}p_\tau(A_i,P)-(d-1)p_\tau(P)
                -\sum_{i=1}^d p_\tau(A_i,B_i)\le0 .
 \label{eq:Bell}
\end{equation}
For a deterministic assignment let $a_i,y\in\{0,1\}$ be the binary answers and let $j$ be Bob's other answer. The score is $(\sum_i a_i-d+1)y-a_j$. The first term can be positive only if all the binary answers are one, in which case $a_j=1$ cancels it. The all-zero binary assignment attains the local bound.

The corresponding Bell operator is
\begin{equation}
 H_d=\left(\sum_i A_i-(d-1)I\right)\otimes P-\sum_i A_i\otimes B_i,
 \qquad \cI_d(\tau)=\tr(H_d\tau).
 \label{eq:operator}
\end{equation}
For a vector $x$, let $[x]=xx^\dagger$. Denote the standard basis vectors by $e_i$, the all-ones vector by $\one$, and set $J_d=[\one]$, $f=\one/\sqrt d$, $P=[f]$ and $Q=I-P$. We always use $B_i=[e_i]$. The idea is to suppress the last sum in Eq.~\eqref{eq:Bell} while making Alice likely to answer yes for \emph{every} setting conditional on Bob obtaining $P$.

\subsection{A common certificate for the two components}

A PPT map is completely positive (CP) and completely copositive, meaning that its composition with transposition is CP. We reserve the word channel for a trace-preserving CP map. The unnormalized Choi matrix of $\Phi$ is
\begin{equation}
 J(\Phi)=\sum_{i,k}\ket i\bra k\otimes\Phi(\ket i\bra k).
\end{equation}
Thus a PPT map has a positive Choi matrix with positive partial transpose.

To establish zero key for the mixture, we certify both components within the same convex family. We use the following form of the criterion of Blakaj \emph{et al.}~\cite[Definition~4.1, Lemma~4.2, Proposition~4.3 and Theorems~5.1--5.2]{Blakaj}.

\begin{lemma}[Certified family]\label{lem:cert}
Let $\cC=\cL\otimes\cM$ be a product of CP maps and let $\chi$ be a bipartite input vector. Suppose that a linear map $\cS$ satisfies
\begin{equation}
 \cC+\cS,\quad \cC-\cS,\quad \cS\circ{\mathsf T}\quad\text{are CP},
 \qquad \cS([\chi])=\cC([\chi]),
 \label{eq:cert}
\end{equation}
where $\mathsf T$ transposes the entire input. Let $\Z$ be the convex hull of all normalized nonzero outputs $\cC([\chi])/\tr\cC([\chi])$ admitting such a certificate. This family is stable under tensor products and under separable CP operations followed by normalization whenever the output is nonzero. Every state in $\Z$ has zero distillable key.
\end{lemma}

Here $\Z$ uses only finite mixtures. It lies in the closed family $\mathcal Z_{\mathrm{cert}}$ of Ref.~\cite[Definition~4.1 and Proposition~4.3]{Blakaj}. Appendix~\ref{app:key} gives a proof for the family used here. On any number of copies, the probability of passing a private-state test with key dimension $k$ is at most $1/k$, regardless of the shield dimension~\cite{Gao,Blakaj}. This bound holds even after a successful branch of a two-way protocol.

We need two applications of Lemma~\ref{lem:cert}.
\begin{enumerate}
\item If both local maps are PPT, take $\cS=\cC$. Mixed inputs are also allowed, by convexity after normalizing each nonzero contribution. In particular, we can treat the Choi matrix of a composition of PPT maps. Indeed, for $X=J(\Phi)$ and $Y=J(\Psi)$ the composition has entries
\begin{equation}
 R_{ij,kl}=\sum_{e,g}X_{ie,kg}Y_{ej,gl}.
 \label{eq:contract}
\end{equation}
Use $\sum_e\ket{ee}$ as input and take the two local Choi matrices to be $X$ with the factors interchanged, and $Y$. Exchanging the factors of $X$ preserves positivity and the PPT property. This proves that the normalization of every nonzero $R$ in Eq.~\eqref{eq:contract} belongs to $\Z$. In particular, $\Z$ contains all separable states, since constant local preparation maps produce any product state and $\Z$ is convex.
\item The five-dimensional Werner state
\begin{equation}
 V=\frac{23I_{25}-5\swap}{550},\qquad \swap\ket{ij}=\ket{ji},
 \label{eq:werner}
\end{equation}
belongs to $\Z$ by the explicit certificate of Faisal~\cite[Eq.~(5), Sec.~VII B and Table~III]{Faisal}. Let $J=J(\cC)$ and denote the auxiliary Choi matrix by $D=J(\cS)$. The certificate gives $J\pm D\succeq0$, $D^{\Gamma_{\rm in}}\succeq0$ and $(J-D)(\bar\chi\otimes I)=0$. These imply Eq.~\eqref{eq:cert} by the Choi criterion and compression to $\bar\chi$ on the input. Appendix~\ref{app:check} describes an independent exact check.
\end{enumerate}

\section{The five-dimensional construction}\label{sec:five}

We now fix $d=5$. The key to the construction is a PPT operator $R$ that annihilates each $\ket{ii}$ but leaves Alice with a nearly pure state when Bob obtains $P$. The kernel serves two purposes. It suppresses the coincidence probabilities in the Bell test and provides a direction in which a small Werner contribution can change the sign of the partial transpose.

\subsection{A pair of PPT maps}

Let $\mathcal E$ be the ten unordered pairs of elements of $\{1,\ldots,5\}$. Our maps act as $M_5\xrightarrow{\Phi}M_{10}\xrightarrow{\Psi}M_5$. In $X=J(\Phi)$, keep only the coordinates $(i,e)$ with $i\in e$. In $Y=J(\Psi)$, keep only $(e,j)$ with $j\notin e$. Set all rows and columns outside these sets to zero. On the retained coordinates put
\begin{equation}
 X_{ie,kg}=
 \begin{cases}
 (1+\delta)/16-L/4+L\mathbf1_{e=g},&i=k,\\
 \mathbf1_{e=g},&i\ne k .
 \end{cases}
 \label{eq:X}
\end{equation}
For $Y$ impose the additional rule $Y_{ej,gl}=0$ if $j$ or $l$ lies in $e\cup g$. Otherwise set
\begin{equation}
 Y_{ej,gl}=
 \begin{cases}
 1/9-M/3+M\mathbf1_{j=l},&e=g,\\
 (c-u)/2+u\mathbf1_{j=l},&|e\cap g|=1,\\
 \ell,&e\cap g=\varnothing .
 \end{cases}
 \label{eq:Y}
\end{equation}
All coefficients are rational. Our choice is
\begin{equation}
 \begin{gathered}
 L=1740,\qquad \delta=\frac{15}{6961},\qquad M=9715568,\qquad u=3336096,\\
 w=\frac{207}{10^9},\qquad c=\frac{1-w}{2},\qquad
 \ell=1-\frac{2725}{10^{10}} .
 \end{gathered}
 \label{eq:parameters}
\end{equation}

The large entries in Eq.~\eqref{eq:parameters} allow us to control two different parts of the spectrum. Each diagonal block of $Y$ has eigenvalue $1/3$ along its constant vector and eigenvalue $M$ in the two orthogonal directions. For adjacent pairs the common two-dimensional block has eigenvalues $c$ and $u$. Varying $M$ and $u$ changes the eigenvalues on the nonconstant directions while keeping the block sums fixed. Those sums determine Alice's state conditional on $P$.

\begin{lemma}\label{lem:psd}
The matrices $X$ and $Y$ are positive semidefinite and invariant under either partial transpose. Their ranks are $16$ and $30$, respectively.
\end{lemma}
\begin{proof}
The transpose symmetries follow from the support rules and Eqs.~\eqref{eq:X} and~\eqref{eq:Y}. Appendix~\ref{app:positive} proves positivity and the rank statements. The proof reduces the delicate part of the test for $Y$ to two matrices of order two.
\end{proof}

The contraction in Eq.~\eqref{eq:contract} now gives $R^\Gamma=R\succeq0$. A pair $e$ contributing to the row $(i,j)$ must contain $i$ and avoid $j$, so $R\ket{ii}=0$ for every $i$.

\subsection{A Bell violation from the PPT component}

To evaluate $R$, write
\begin{align}
 x&=(1+\delta)/16+3L/4,& x'&=x-L,\nonumber\\
 y&=1/9+2M/3,& y'&=y-M,\nonumber\\
 D_0&=3xy+3x'(c+u),& D_1&=2xy'+x'(c-u).
 \label{eq:weights}
\end{align}
The entry $R_{ij,kl}$ vanishes if $\{i,k\}\cap\{j,l\}\ne\varnothing$. The remaining entries are
\begin{equation}
\begin{array}{c|cc}
 &j=l&j\ne l\\ \hline
 i=k &D_0&D_1\\
 i\ne k &y&y'
\end{array}.
\label{eq:four}
\end{equation}
Indeed, for $i\ne k$ only $e=g=\{i,k\}$ contributes. For $i=k$, each of $e,g$ contains $i$ and avoids both $j$ and $l$. There are three choices for each pair when $j=l$ and two otherwise.

Summing Eq.~\eqref{eq:four} gives
\begin{align}
 (I\otimes\bra f)R(I\otimes\ket f)&=(J_5+\eta I)/5,
 &\eta&=4D_0+12D_1-1=\frac{5630138979}{1740250000000},\label{eq:cond}\\
 \tr_B R&=(4D_0-3y)I+3yJ_5 . \label{eq:marg}
\end{align}
For example, the off-diagonal entries in the first line are $(3y+6y')/5=1/5$. The conditional operator has one eigenvalue $(5+\eta)/5$ and four eigenvalues $\eta/5$. This concentration along $f$ is the source of the Bell violation.

Put
\begin{equation}
 a=\frac{13}{76},\qquad b=\frac{17}{20},\qquad
 F_Z=(Q+aP)\otimes(P+bQ),\qquad Z=F_ZRF_Z .
 \label{eq:F}
\end{equation}
Alice uses the five yes projectors
\begin{equation}
 A_i=\frac{[65e_i+63\one]}{32260}
    =\alpha[(Q+a^{-1}P)e_i],\qquad
 \alpha=\frac{5a^2}{1+4a^2}.
 \label{eq:alice}
\end{equation}
The corresponding no projectors are $I-A_i$. The factor on Alice in Eq.~\eqref{eq:F} maps $A_i$ by congruence to $\alpha B_i$. For $b=1$ the last sum in Eq.~\eqref{eq:Bell} therefore vanishes. We will use this choice for the channel construction. For the state, taking $b$ slightly below one reduces the trace at a quadratic cost in the coincidences.

Indeed, $(P+bQ)e_i=b e_i+(1-b)f/\sqrt5$. The kernel condition removes every term containing $\ket{ii}$ from the coincidence probability. With $m=p_Z(P)$, Eq.~\eqref{eq:cond} gives
\begin{equation}
 m=\frac{a^2(5+\eta)+4\eta}{5},\qquad
 p_Z(A_i,P)=\frac{\alpha(1+\eta)}5,\qquad
 p_Z(A_i,B_i)=\frac{\alpha(1+\eta)(1-b)^2}{25}.
 \label{eq:probs}
\end{equation}
Consequently, using also Eq.~\eqref{eq:marg},
\begin{align}
 h=\cI_5(Z)&=\alpha(1+\eta)\left(1-\frac{(1-b)^2}{5}\right)-4m
   =\frac{5407261321254120021}{1621336629200000000000}>0,\label{eq:h}\\
 T_Z=\tr Z&=b^2\big[20D_0-(1-a^2)(4D_0+12y)\big]+(1-b^2)m \nonumber\\
 &=\frac{29497621222142566080043765793267}{120620208000000000000}.
 \label{eq:trace}
\end{align}
Set $\sigma=Z/T_Z$. It has rank 20 by the support calculation in Eq.~\eqref{eq:Rsupport} below, since $F_Z$ is invertible. It is PPT and belongs to $\Z$ by Lemma~\ref{lem:cert}. Its score is $h/T_Z\simeq1.36376\times10^{-14}$. This proves part~(i) of Theorem~\ref{th:main} and already gives an explicit example for \seone.

There is an independent way to see why $\KD(\sigma)=0$. The normalized Choi matrices $X$ and $Y$ describe two PPT links. A projection onto a maximally entangled vector at the relay gives $R$ up to normalization, and the endpoint filters in $F_Z$ give $\sigma$. Any finite number of copies of $\sigma$ can thus be prepared with nonzero probability from PPT links. Theorem~1 and Corollary~1 of Blakaj, Theurer and Horodecki~\cite{BTH} rule out distillation of a private bit between the endpoints in this setting.

\subsection{Two full-rank NPT states}\label{sec:npt}

Let $\swap$ be the swap from Eq.~\eqref{eq:werner} and define
\begin{equation}
 C_A=Q+\tfrac35 P,\qquad C_B=Q+\tfrac27 P,\qquad
 F_N=C_A\otimes C_B,\qquad N=F_N(23 I_{25}-5\swap)F_N .
 \label{eq:N}
\end{equation}
For $t\ge0$ put
\begin{equation}
 \boxed{\displaystyle \rho_t=\frac{Z+tN}{T_Z+tT_N}
 =(1-s_t)\sigma+s_t\frac{N}{T_N}},\qquad
 T_N=\tr N,\qquad s_t=\frac{tT_N}{T_Z+tT_N}.
 \label{eq:rho}
\end{equation}
The parameter $t$ multiplies the unnormalized operator $N$. Its weight after normalization is $s_t$. We give explicit data for
\begin{equation}
 t_1=\frac{1}{2\,000\,000},\qquad t_2=\frac{1}{21\,560}.
 \label{eq:choices}
\end{equation}
All filters in Eqs.~\eqref{eq:F} and~\eqref{eq:N} specify the state before the test. Neither party discards any measurement outcome.

\begin{proof}[Proof of Theorem~\ref{th:main}\,\textup{(ii)}]
Since $23I-5\swap\succeq18I$ and $F_N$ is invertible, $N$ is positive definite, as is $\rho_t$ for $t>0$. Local filtering of $V$ in Eq.~\eqref{eq:werner} gives $N/T_N\in\Z$. Its zero key also follows from Ref.~\cite[Proposition~6 and Sec.~IX]{Faisal}. What matters for mixing is that both $N/T_N$ and $\sigma$ belong to the same convex family $\Z$. Lemma~\ref{lem:cert} therefore gives $\KD(\rho_t)=0$. This implies $\ED(\rho_t)=0$ since a singlet yields a secret bit.

Put $\Omega=\sum_i\ket{ii}$ and $v=F_Z^{-1}\Omega$. The real product filters give
\begin{equation}
 Z^\Gamma=Z,\qquad Zv=0,\qquad N^\Gamma=23F_N^2-5[F_N\Omega] .
 \label{eq:pt}
\end{equation}
The partial transpose of the unfiltered Werner operator is negative on $\Omega$. To retain this sign, we choose the filters so that $F_Nv$ is close to a multiple of $\Omega$. In fact, $F_Nv$ is the vectorization of $b^{-1}Q+qP$, where $q=6/(35a)$. The two coefficients are about $1.18$ and $1.00$. Substitution gives
\begin{align}
 \frac{\bra v\rho_t^\Gamma\ket v}{\langle v|v\rangle}
 &=\frac{t}{T_Z+tT_N}\,
 \frac{23(4/b^2+q^2)-5(4/b+q)^2}{4/b^2+1/a^2}\nonumber\\
 &=-\frac{t}{T_Z+tT_N}\frac{46645308}{148505525}<0
 \qquad(t>0).
 \label{eq:negative}
\end{align}
There is exactly one negative eigenvalue because $Z+tN^\Gamma$ is a positive definite matrix minus a positive rank-one operator.

For any local effects $E,G$ put $E'=C_A E C_A$ and $G'=C_B G C_B$. The swap identity gives $p_N(E,G)=23\,\tr(E')\tr(G')-5\,\tr(E'G')$. Using Eq.~\eqref{eq:alice} we find
\begin{equation}
 T_N=\frac{95344}{245},\qquad r=\cI_5(N)=-\frac{129658616}{1975925},\qquad
 b_t=\cI_5(\rho_t)=\frac{h+t\,r}{T_Z+tT_N}.
 \label{eq:score}
\end{equation}
Equations~\eqref{eq:h} and~\eqref{eq:trace} now give the two exact scores
\begin{align*}
 b_{t_1}&=\frac{31481907584355983163480}{2331403488534483850285054010340043879}>0,\\
 b_{t_2}&=\frac{1497892219764979664955720}{1256626480320178546281422570944317250781}>0 .
 \qedhere
\end{align*}
\end{proof}

Both signs persist throughout $0<t<h/(-r)\simeq5.08\times10^{-5}$. The choice of $t$ is independent of the number of copies available for key distillation.

The conclusion of Theorem~\ref{th:main}\,\textup{(ii)} extends to $\C^m\otimes\C^n$ for all $m,n\ge5$. Embed either state in the first five levels on each side, extend $A_i$ and $P$ by zero and add the projector onto Bob's unused levels to $B_1$. This preserves the score and the negative eigenvalue. Mixing in a sufficiently small rational weight of $I_{mn}/(mn)$ gives full rank, preserves both strict signs by continuity and keeps the state in $\Z$ by Lemma~\ref{lem:cert}.

\begin{table}[tb]
\centering
\caption{Two choices of the Werner contribution in Eq.~\eqref{eq:rho}. The probabilities are independent of $i$. The Rayleigh quotient bounds the least eigenvalue $\lambda_t$ from above. The last two rows give the white-noise thresholds for the specified Bell test and for a negative partial transpose. All values are rounded.}
\label{tab:values}
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & $t_1=1/2\,000\,000$ & $t_2=1/21\,560$\\
\midrule
Werner weight $s_t$ & $7.95665\times10^{-16}$ & $7.38094\times10^{-14}$\\
$p_{\rho_t}(P)$ & $1.30322\times10^{-13}$ & $1.31830\times10^{-13}$\\
$p_{\rho_t}(A_i,P)$ & $1.07457\times10^{-13}$ & $1.07583\times10^{-13}$\\
$p_{\rho_t}(A_i,B_i)$ & $4.98603\times10^{-16}$ & $1.88000\times10^{-15}$\\
Bell score $b_t$ & $1.35034\times10^{-14}$ & $1.19199\times10^{-15}$\\
$\bra v\rho_t^\Gamma\ket v/\langle v|v\rangle$ & $-6.4219724\times10^{-19}$ & $-5.9573028\times10^{-17}$\\
$\lambda_t$ & $-6.4219795\times10^{-19}$ & $-5.9579085\times10^{-17}$\\
\midrule
$p_{\rm Bell}(t)$ & $1.68793\times10^{-14}$ & $1.48999\times10^{-15}$\\
$p_{\rm NPT}(t)$ & $1.60549\times10^{-17}$ & $1.48948\times10^{-15}$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Which component supplies the Bell violation?}
Table~\ref{tab:values} shows how little of the Werner component enters either state. It scores $r/T_N\simeq-0.168618$. In fact, $N/T_N$ admits a local model whenever \emph{at least one party} has at most four measurement settings. To extend Bob's system, label Alice's factor by $0$ and Bob's four factors by $1,\ldots,4$. Set $\beta=5/23$, $\tau=\tr(C_B^\dagger C_B)$ and $\Lambda_B=C_B^\dagger C_B/\tau$. Each swap satisfies $\swap_{0j}\preceq I$, so
\[
 Y'=I-\beta\sum_{j=1}^4\swap_{0j}
       +3\beta\Lambda_B\otimes I^{\otimes4}
 \succeq (1-4\beta)I=\tfrac3{23}I .
\]
Apply $C_A\otimes C_B^{\otimes4}$ by congruence and trace out factors $2,3,4$. Each swap with $j>1$ contributes, before multiplication by $-\beta$,
\[
 \tau^2(C_A C_B^\dagger C_B C_A^\dagger)\otimes(C_B C_B^\dagger).
\]
The last term in $Y'$ cancels these three contributions, leaving $\tau^3N/23$. Normalization gives a symmetric extension to four copies of Bob's system. Interchanging the parties gives a separate extension on Alice's side. Measuring one setting on each copy gives a joint distribution of the corresponding outcomes and hence a local model~\cite{TDS}. By linearity, in any such test a violation by $\rho_t$ implies a violation by $\sigma$ with the same measurements.

\paragraph{Scale of the violation.}
For $t_1$, Alice answers yes with probability about $0.825$ conditional on $P$ for each setting. This exceeds the threshold $0.8$ for vanishing coincidences, but $P$ occurs only about once in $7.7\times10^{12}$ uses of Bob's binary measurement. To estimate the resulting statistical cost, choose the ten setting pairs uniformly. Let $A$ denote Alice's yes event, $P$ Bob's binary yes event and $M$ the event that Bob measures in the computational basis and outputs Alice's setting label. The per-round score
\[
 X_{\rm round}=10\big(\one_{A\cap P}-\tfrac45\one_P-\one_{A\cap M}\big)
\]
has mean $b_t$. With $q_0=p_{\rho_t}(P)$, $q_1=p_{\rho_t}(A_i,P)$ and $q_2=p_{\rho_t}(A_i,B_i)$, its variance is $50[q_1/25+16(q_0-q_1)/25+q_2]-b_t^2$. For a mean five standard errors above zero, the estimate $25\,\mathrm{Var}(X_{\rm round})/b_t^2$ gives $1.33\times10^{17}$ independent trials for $t_1$ and $1.91\times10^{19}$ for $t_2$. The greater noise tolerance of $t_2$ thus comes at the cost of about $143$ times as many trials. This estimate concerns one estimator. It gives neither an optimal sample size nor a finite-sample significance level.

The same probabilities quantify two imperfections for $t_1$. Let $q_A=p_{\rho_{t_1}}(A_i,I)$ and $q_\times=p_{\rho_{t_1}}(A_i,B_j)$ for $j\ne i$. If Bob loses a fraction $p_{\rm loss}$ of his five-outcome results independently and replaces each by a uniform label, the score decreases by $p_{\rm loss}(q_A-5q_2)$. It vanishes at $p_{\rm loss}\simeq4.15\times10^{-13}$. Alternatively, rotating just two computational basis vectors by an angle $\theta$ reduces the score by $2(q_\times-q_2)\sin^2\theta$, since the cross terms cancel by permutation symmetry. The first zero occurs at $\theta\simeq9.11\times10^{-7}$ radians.

\subsection{Two white-noise thresholds}\label{sec:noise}

What is the best balance between the Bell violation and the negative eigenvalue? We vary only $t$, keeping all filters and measurements fixed. The states
\[
 \rho_{t,p}=(1-p)\rho_t+pI_{25}/25,\qquad 0\le p\le1,
\]
have zero key throughout by convexity of $\Z$. Let $\lambda_t=\lambda_{\min}(\rho_t^\Gamma)$. Since $\cI_5(I_{25}/25)=-4/5$, the Bell score after adding noise is $(1-p)b_t-4p/5$, while the least partial-transpose eigenvalue becomes $(1-p)\lambda_t+p/25$. For $0<t<h/(-r)$ the two thresholds are therefore
\begin{equation}
 p_{\rm Bell}(t)=\frac{b_t}{b_t+4/5},\qquad
 p_{\rm NPT}(t)=\frac{-25\lambda_t}{1-25\lambda_t}.
 \label{eq:thresholds}
\end{equation}
Both strict inequalities hold exactly when $0\le p<\min\{p_{\rm Bell}(t),p_{\rm NPT}(t)\}$.

A two-dimensional calculation gives $\lambda_t$ exactly. The operators $Z$ and $N^\Gamma$ commute with simultaneous permutations of the two local bases. The subspace fixed by every such permutation consists of vectorized matrices with constant diagonal and constant off-diagonal entries. An orthonormal basis is
\[
 u_0=\operatorname{vec}(P)=\ket{ff},\qquad
 u_1=\tfrac12\operatorname{vec}(Q).
\]
Here $\Omega=u_0+2u_1$ and $v=u_0/a+2u_1/b$. On this subspace $R\Omega=0$ and $\bra{u_0}R\ket{u_0}=(5+\eta)/5$ by Eq.~\eqref{eq:cond}. The filters $F_Z$ and $F_N$ act diagonally with entries $(a,b)$ and $(s,1)$, respectively, where $s=6/35$. Equations~\eqref{eq:F} and~\eqref{eq:pt} therefore give the restrictions of $Z$ and $N^\Gamma$,
\begin{equation}
 A_\star=\frac{5+\eta}{20}
 \begin{pmatrix}4a^2&-2ab\\-2ab&b^2\end{pmatrix},\qquad
 B_\star=\begin{pmatrix}18s^2&-10s\\-10s&3\end{pmatrix}.
 \label{eq:compress}
\end{equation}
Since $v$ gives a negative expectation and the negative eigenvalue is unique, we have $\lambda_t=\lambda_{\min}(A_\star+tB_\star)/(T_Z+tT_N)$. In particular, the Rayleigh quotient in Eq.~\eqref{eq:negative} is close to $\lambda_t$ but differs from it, as Table~\ref{tab:values} shows.

The Bell threshold decreases strictly with $t$. As a function of the increasing weight $s_t$, the least eigenvalue is concave, starts at zero and is negative for every $s_t>0$. It must therefore decrease strictly, so $p_{\rm NPT}$ increases strictly. At opposite ends of the interval one or the other threshold vanishes. Their unique crossing maximizes the smaller threshold. Equating the two gives $b_t=-20\lambda_t$, or equivalently
\begin{equation}
 \det\!\left(A_\star+tB_\star+\frac{h+t\,r}{20}I_2\right)=0,\qquad
 0<t<h/(-r).
 \label{eq:crossing}
\end{equation}
The optimum occurs at $t_*\simeq4.6383594226\times10^{-5}$ with common threshold $1.4895222453\times10^{-15}$. The first choice $t_1$ retains $99.016\%$ of the PPT score. The second choice $t_2$ gives a smaller violation but raises the joint noise tolerance by a factor of about $92.77$, reaching more than $99.99\%$ of the optimum. Even Eq.~\eqref{eq:negative} alone suffices for the NPT check at $t_2$ and $p=1.489\times10^{-15}$, where the Bell score is still positive.

\subsection{From states to correlations}\label{sec:di}

Fix $\rho=\rho_{t_j}$ for either $j=1$ or $j=2$. Let $p_\tau$ be the complete conditional probability table of our measurements on a state $\tau$. Write $K_{\rm DI}(p)$ for the per-use device-independent key rate guaranteed from $p$ against quantum adversaries. The adversary may hold a purification of the source and keep quantum information until all public communication is over.

\begin{corollary}\label{cor:di}
The correlations $p_\rho$ violate Eq.~\eqref{eq:Bell} and satisfy $K_{\rm DI}(p_\rho)=0$, even when the parties choose their inputs privately and adaptively and can discuss their data in both directions.
\end{corollary}
\begin{proof}
Any secure protocol must work for the realization in which the source distributes independent copies of $\rho$ and Eve holds their purification. In this realization the devices simply implement the specified local measurements. Private input choices, local processing and public discussion together constitute a two-way protocol on $\rho^{\otimes n}$. The same realization gives an upper bound for every protocol, so
\begin{equation}
 0\le K_{\rm DI}(p_\rho)\le\KD(\rho)=0 .
 \label{eq:DI}
\end{equation}
The violation follows from Eq.~\eqref{eq:score}.
\end{proof}

Is every nonlocal correlation useful for device-independent key distribution~\cite{IIS}? Zhang and Chen~\cite[Theorem~2]{ZhangKey} already gave a negative answer. Although their result is formulated for individual nonsignalling attacks, the attack they construct admits a quantum realization. This suffices to rule out a positive key rate guaranteed against arbitrary quantum adversaries. Every state realizing their CHSH-violating correlations is nevertheless distillable~\cite{Masanes}. For the correlations of Corollary~\ref{cor:di}, the underlying state itself has zero distillable key. Proposition~\ref{prop:ball} below extends this result to a relatively open set of nonlocal correlations.

Corollary~\ref{cor:di} also covers the restricted protocol classes discussed by Camalet~\cite[Sec.~VI]{Camalet} and Farkas \emph{et al.}~\cite[Discussion]{Farkas}. Our example does not address the particular two-qubit Werner correlations of Ref.~\cite{Farkas} or the two-setting binary scenario discussed in Ref.~\cite{Camalet}. Our proof does not supply an individual attack of the kind used in Ref.~\cite{ZhangKey}.

The thresholds in Sec.~\ref{sec:noise} apply to white noise. To handle arbitrary perturbations while keeping the key zero, we move the centre of a small ball towards the maximally mixed state.

\begin{proposition}\label{prop:ball}
Let $\varepsilon=10^{-18}$ and $\bar\rho=(1-\varepsilon)\rho+\varepsilon I_{25}/25$. Every operator
\begin{equation}
 \tau=\bar\rho+\Delta,\qquad
 \Delta=\Delta^\dagger,\quad \tr\Delta=0,\quad \|\Delta\|_2<10^{-20}
 \label{eq:ball}
\end{equation}
is a full-rank NPT state with zero distillable key and violates Eq.~\eqref{eq:Bell} with the same measurements. Here $\|\cdot\|_2$ is the Hilbert--Schmidt norm. The resulting correlations form a relatively open set in the $35$-dimensional no-signalling affine space.
\end{proposition}
\begin{proof}
Write $\tau=(1-\varepsilon)\rho+\varepsilon\omega$, where $\omega=I_{25}/25+\Delta/\varepsilon$. We have $\tr\omega=1$ and $\lambda_{\min}(\omega)\ge 1/25-\|\Delta/\varepsilon\|_2>1/25-0.01>0$. Since $0.01<1/\sqrt{600}$, the separable ball of Gurvits and Barnum~\cite[Corollary~3]{GB} contains $\omega$. Thus $\tau$ is positive definite and belongs to $\Z$ by convexity.

Partial transposition preserves the Hilbert--Schmidt norm, so $\Delta$ changes the normalized expectation in Eq.~\eqref{eq:negative} by at most $\|\Delta\|_2$. The Bell operator obeys $\|H_5\|_2\le10+4\sqrt5<19$ by the triangle inequality. Equations~\eqref{eq:negative} and~\eqref{eq:score} now give
\begin{align}
 \frac{\bra v\tau^\Gamma\ket v}{\langle v|v\rangle}
 &<-(1-\varepsilon)\,6.42\times10^{-19}+\varepsilon/25+10^{-20}<0,\\
 \cI_5(\tau)&>(1-\varepsilon)\,1.19\times10^{-15}-4\varepsilon/5-19\times10^{-20}>0 .
\end{align}

It remains to determine the rank of the measurement map. If $c_0I+\sum_i c_i A_i=0$, the $(j,k)$ entry for $j\ne k$ gives
\[
 4095(c_j+c_k)+3969\sum_i c_i=0 .
\]
Thus all five $c_i$ with $i>0$ are equal and hence zero. On Bob's side, $\{I,B_1,\ldots,B_4,P\}$ is independent by inspection of an off-diagonal entry and the fifth diagonal entry. The 36 tensor products of the two local sets are therefore linearly independent. Fixing the trace leaves five marginals on each side and 25 independent joint probabilities. These are coordinates on the full no-signalling affine space. The measurement map is consequently a surjective affine map from the $624$-dimensional trace-one space and takes open sets to open sets. Applying the argument of Corollary~\ref{cor:di} to each $\tau$ proves that all these correlations have zero device-independent key.
\end{proof}

\section{Bell tests for compositions of PPT channels}\label{sec:six}

A map is entanglement breaking if applying it to one part of any bipartite input always gives a separable output, or equivalently if its Choi matrix is separable~\cite{HSR}. The PPT-squared conjecture asked whether two successive PPT maps always have this property. Following problem \petwo{}~\cite{PE2}, put
\begin{equation}
 \dcp=\min\{d:\ \exists\ \text{PPT maps }\Phi,\Psi:M_d\to M_d
                 \text{ with }J(\Psi\circ\Phi)\text{ entangled}\}.
 \label{eq:dcp}
\end{equation}
The maps may differ and need not preserve trace. The second minimum $\dtp$ in \petwo{} requires the square of a single trace-preserving PPT channel.

The two PPT maps on $M_{10}$ in Ref.~\cite[Theorem~1.2 and Eqs.~(6.4)--(6.5)]{OpenAI} arise from a $10\to6\to10$ construction by embedding the intermediate space in $\C^{10}$~\cite[Eq.~(S83) and Theorem~S22]{DBH}. Our $6\to6\to6$ pair keeps the intermediate dimension and reduces both endpoints to six. For the square of a single channel, Ref.~\cite[Theorem~1.3]{OpenAI} gave an example in dimension twenty-one. Correia subsequently reduced the upper bound on $\dtp$ to ten~\cite{Correia}. Higher powers of a single channel were studied in Ref.~\cite{CF}. If the intermediate dimension is unrestricted, one can instead ask how small the input or output system can be~\cite{C12}. Henry gave a trace-preserving example with dimensions $6\to10\to10$~\cite[Theorem~5]{Henry}. The first part of Theorem~\ref{th:channels} reduces both endpoints to five.

\subsection{From a reference filter to a channel input}\label{sec:normal}

A channel is antidegradable when a second channel acting on its environment can reproduce its output. Equivalently, its normalized Choi state has an extension to $ABB'$ with equal $AB$ and $AB'$ marginals, where $A$ is the reference~\cite[Lemma~5]{Myhr}. Such an extension gives a local model for any two settings on the output~\cite{TDS}. Indeed, Bob can measure one setting on $B$ and the other on $B'$. Their joint outcomes provide the hidden variable, and Alice's response is obtained from her conditional state. A filter on the reference preserves this extension, whereas a filter on the output need not do so.

Consider PPT maps $\Phi:M_d\to M_s$ and $\Psi:M_s\to M_d$. Write $R_d=J(\Psi\circ\Phi)$ and define
\begin{equation}
 K_\Psi=\Psi^*(I_d),\qquad K=\Phi^*(K_\Psi)=(\tr_B R_d)^T .
 \label{eq:defHK}
\end{equation}
Suppose $K_\Psi$ and $K$ are positive definite. With $\Ad_V(A)=VAV^\dagger$, set
\begin{equation}
 \widehat\Phi=\Ad_{K_\Psi^{1/2}}\circ\Phi\circ\Ad_{K^{-1/2}},
 \qquad \widehat\Psi=\Psi\circ\Ad_{K_\Psi^{-1/2}}.
 \label{eq:TP}
\end{equation}
This normalization also appears in the work of Soga~\cite{Soga} and Titov~\cite{Titov}. The adjoint of each new map sends the identity to the identity, and the congruences preserve the PPT property. The two middle factors cancel, so the Choi matrix of the composite channel is
\begin{equation}
 \widehat R_d=(L_{\rm ref}\otimes I)R_d(L_{\rm ref}^\dagger\otimes I),
 \qquad L_{\rm ref}=(K^{-1/2})^T .
 \label{eq:choitp}
\end{equation}

It suffices to find a reference operator $G$ for which
\begin{equation}
 g_d=\tr\!\left[H_d(G\otimes I)R_d(G^\dagger\otimes I)\right]>0,
 \label{eq:gdef}
\end{equation}
where $H_d$ is the Bell operator of Eq.~\eqref{eq:operator}. To see this, put $T_0=G L_{\rm ref}^{-1}$ and prepare the normalized input
\begin{equation}
 \ket{\psi_d}=\frac{(T_0\otimes I)\ket{\Omega_d}}{\sqrt{\tr(T_0^\dagger T_0)}},
 \qquad \ket{\Omega_d}=\sum_{i=1}^d\ket{ii}.
 \label{eq:input}
\end{equation}
In both constructions $G$ is invertible, so $T_0$ is invertible and $\ket{\psi_d}$ has Schmidt rank $d$. After the second system passes through the two channels, the Bell score is $g_d/\tr(T_0^\dagger T_0)$. Thus the filter can be absorbed into the preparation, and the test requires no postselection. An extension of $\widehat R_d/d$ on the output would survive the reference filter $T_0$, rescaled if necessary. This contradicts the positive score.

The same argument supplies an explicit dual witness. Define
\begin{equation}
 W=-(T_0^\dagger\otimes I)H_d(T_0\otimes I).
\end{equation}
Then
\begin{equation}
 \tr(W\widehat R_d)=-g_d<0,\qquad W_{AB}+W_{AB'}\succeq0 ,
 \label{eq:dual}
\end{equation}
with identities on unused factors understood. For the second assertion consider the positive operator
\[
 D_{ABB'}=\sum_j\left[\sum_{i\ne j}(I-A_i)\otimes P
                  +A_j\otimes(I-P)\right]\otimes B_j .
\]
Adding its conjugate under the swap of $B$ and $B'$ gives $-(H_d)_{AB}-(H_d)_{AB'}$. Congruence on $A$ by $T_0$ gives the second inequality in Eq.~\eqref{eq:dual} on the entire tripartite space. Any extension of the normalized Choi state would give this positive operator expectation $-2g_d/d$.

\subsection{Five-dimensional input and output}\label{sec:fivechannels}

For the first pair in Theorem~\ref{th:channels}, take $R_5=R$ from Sec.~\ref{sec:five} and use only $G=Q+aP$ on the reference. This amounts to setting $b=1$ in Eq.~\eqref{eq:F}, so all five matching coincidences vanish. Equation~\eqref{eq:probs} gives the unnormalized score
\begin{equation}
 g_5=\alpha(1+\eta)-4m
     =\frac{19893409168265151}{5066676966250000000}>0 .
 \label{eq:g5}
\end{equation}

We still need to check that the normalization in Eq.~\eqref{eq:TP} is well defined. Write $\Pi_d=\sum_{i\ne j}\pr{ij}$ on $\C^d\otimes\C^d$. Let $\mu>0$ be the least eigenvalue of $Y$ on the 30 active coordinates $(e,j)$, $j\notin e$, and denote the projection onto these coordinates by $P_Y$. Lemma~\ref{lem:psd} gives $Y\succeq\mu P_Y$, whence $K_\Psi\succeq3\mu I_{10}$ by a partial trace.

Equation~\eqref{eq:contract} is the compression of $X\otimes Y$ by the map $\ket{ij}\mapsto\sum_e\ket{ie}\ket{ej}$. Replacing $Y$ by $\mu P_Y$ therefore gives a lower bound for $R$. For each $e$, the active slice of $X$ on that pair is $\left(\begin{smallmatrix}x&1\\1&x\end{smallmatrix}\right)$ with $x$ from Eq.~\eqref{eq:weights}. Exactly three pairs contain $i$ and avoid $j$ when $i\ne j$. Hence
\begin{equation}
 R\succeq3\mu(x-1)\Pi_5,\qquad
 K\succeq12\mu(x-1)I_5,\qquad
 \supp R=\operatorname{ran}\Pi_5 .
 \label{eq:Rsupport}
\end{equation}
The support equality uses $R\ket{ii}=0$. Since $x>1$, both normalization matrices are invertible. This proves the first assertion of Theorem~\ref{th:channels}. The intermediate space still has dimension ten, so this construction alone gives no upper bound of five on $\dcp$.

\subsection{A pair acting entirely in dimension six}\label{sec:inc6}

To keep all three dimensions equal, we replace the ten pairs by six triples. Let $T_i$ be the six triples in the first row below and $U_a=\{i:a\notin T_i\}$. A string such as $123$ stands for the set $\{1,2,3\}$.
\begin{equation}
\begin{array}{c|cccccc}
 &1&2&3&4&5&6\\ \hline
 T&123&124&156&256&345&346\\
 U&456&356&234&134&126&125
\end{array}
\label{eq:triples}
\end{equation}
Within each row every two triples intersect, and every label occurs three times. For a set $W$ let $E_W$ be its diagonal indicator and $J_W=E_W J_6 E_W$. For either list $\mathcal V$ define a block matrix $C(\mathcal V,\theta,L)$ by
\begin{equation}
 C_{ii}=\frac{1+\theta}{9}J_{\mathcal V_i}+L(E_{\mathcal V_i}-J_{\mathcal V_i}/3),
 \qquad
 C_{ij}=\frac{E_{\mathcal V_i\cap \mathcal V_j}}{|\mathcal V_i\cap \mathcal V_j|}\quad(i\ne j).
 \label{eq:C6}
\end{equation}
Use the Choi matrices
\begin{equation}
 \begin{gathered}
 X_6=C(T,\delta,L),\qquad Y_6=C(U,\epsilon,M),\\
 (\delta,L,\epsilon,M)=(10^{-3},13000,10^{-8},1300000000).
 \end{gathered}
 \label{eq:XY6}
\end{equation}
The parameters in this subsection are independent of Eq.~\eqref{eq:parameters}.

Both matrices are invariant under partial transpose. To check positivity, restrict each matrix to its 18 incident coordinates. Since each label occurs in just two other triples, the absolute row sums bound the norm of the off-diagonal part by two. Split each triple into its normalized constant vector and its orthogonal complement. On the six constant vectors the compression is $(J_6+\theta I)/3$. On their complement the compression is at least $(L-2)I$, and the cross term has norm at most two. The Schur complement is positive definite if $(L-2)\theta>12$. Both choices satisfy this inequality.

Let the new maps $\Phi,\Psi$ have Choi matrices $X_6,Y_6$, respectively, and write $R_6=J(\Psi\circ\Phi)$. Complementarity gives $R_6\ket{ii}=0$. In fact, the range is exactly the span of the 30 vectors $\ket{ij}$ with $i\ne j$. To see this, compress $X_6\otimes Y_6$ by the map $\ket{ij}\mapsto\sum_a\ket{ia}\ket{aj}$. Restricting to the incident coordinates keeps precisely $a\in T_i\setminus T_j$. The resulting vectors for $i\ne j$ are nonzero and mutually orthogonal. The tensor product is positive definite on those coordinates.

Work in dimension six and set $P=J_6/6$, $G=I-J_6/7$. Take $A_i=[e_i+\one]/9$ and $B_i=[e_i]$. We have $GA_iG=B_i/9$. Since $G$ acts only on Alice and $R_6\ket{ii}=0$, all six matching coincidences vanish after filtering.

Set $x=(1+\delta)/3+2L$. The sum of the entries in a diagonal block of $Y_6$ is $1+\epsilon$, and in every off-diagonal block it is one. Contracting first with $f$ on Bob therefore gives
\begin{equation}
 (I\otimes\bra f)R_6(I\otimes\ket f)
 =\frac{(1+\epsilon)J_6+\eta_6 I}{6},\qquad
 \eta_6=\delta+\epsilon(x-1)=\frac{377998001}{300000000000}.
\end{equation}
Indeed, on a diagonal block of $X_6$ the extra term is $\epsilon$ times its trace $x$. An off-diagonal block is diagonal with trace one. Hence
\begin{align}
 g_6&=\tr\big[H_6(G\otimes I)R_6(G\otimes I)\big]\nonumber\\
 &=\frac16\tr\left[\left(\frac I9-5G^2\right)
                     ((1+\epsilon)J_6+\eta_6 I)\right]\nonumber\\
 &=\frac4{441}(1+\epsilon-449\eta_6)
   =\frac{130278900551}{33075000000000}>0 .
 \label{eq:g6}
\end{align}

To finish the normalization, let $y=(1+\epsilon)/3+2M$. Taking block traces in Eq.~\eqref{eq:C6} gives
\begin{equation}
 K_\Psi=(y-1)I+J_6,\qquad K=\big[(x-1)(y-1)+\delta\big]I+yJ_6 .
 \label{eq:HK}
\end{equation}
Both matrices are positive definite, so Sec.~\ref{sec:normal} completes the proof of Theorem~\ref{th:channels}.\hfill$\square$

Table~\ref{tab:outputs} gives the violations after normalizing the inputs. For comparison, Eqs.~\eqref{eq:g5} and~\eqref{eq:g6} give the unnormalized scores $g_d$. Both channel outputs are PPT. The two NPT states in Table~\ref{tab:values} include an additional Werner contribution. Appendix~\ref{app:check} gives a nearby choice of parameters in dimension six for which both channel Choi matrices and the dual witness are rational.

\begin{table}[tb]
\centering
\caption{Bell scores for a single use of the two composite channels in Theorem~\ref{th:channels}. The input is given by Eq.~\eqref{eq:input}. Ranks refer to the Choi matrices of the first channel, the second channel and their composition, in that order. The scores are rounded.}
\label{tab:outputs}
\begin{tabular}{@{}ccc@{}}
\toprule
Dimensions & Choi ranks & Bell score $g_d/\tr(T_0^\dagger T_0)$\\
\midrule
$5\to10\to5$ & $16,30,20$ & $1.15999717\times10^{-14}$\\
$6\to6\to6$  & $18,18,30$ & $1.16064454\times10^{-17}$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Dimension bounds and antidegradability}\label{sec:dimensions}

An entanglement-breaking channel always has a two-output extension, since its measure-and-prepare realization can prepare the same state on both outputs. The six-dimensional pair therefore gives $\dcp\le6$. The lower bound $\dcp\ge4$ follows from the dimension-three composition theorem~\cite[Corollary~III.1]{CMW}, also proved in Ref.~\cite[Corollary~4]{CYT}. Smaller dimensions embed into three by compression and padding with zeros. This proves Eq.~\eqref{eq:bounds}.

Tomar~\cite[Theorem~1.1]{Tomar} showed that the Choi range of a nonzero composition of two PPT maps contains a nonzero product vector whenever all three dimensions are at most six and at least one is at most five. Thus in common dimension four or five one cannot prove entanglement by excluding all product vectors from the range. A Bell violation can detect entanglement even when product vectors span the range, as our six-dimensional example shows.

\begin{corollary}\label{cor:padding}
For every $d\ge6$ there are two PPT channels on $M_d$ whose composition is not antidegradable. There is also a single PPT channel on $M_{12}$ whose square is not antidegradable.
\end{corollary}
\begin{proof}
For an isometry $V_0:\C^6\to\C^d$, define the encoding and decoding channels
\[
 E(A)=V_0AV_0^\dagger,\qquad
 D(B)=V_0^\dagger BV_0+\tr[(I-V_0V_0^\dagger)B]\,\tau ,
\]
where $\tau$ is a fixed state on $\C^6$. Then $D\circ E=\id_6$. Replace each channel $\Lambda$ of the six-dimensional pair by $E\circ\Lambda\circ D$. Complete positivity and trace preservation are immediate. The PPT property is preserved because conjugating a CP map by input and output transposition gives another CP map. The new composite is $E\circ\widehat\Psi\circ\widehat\Phi\circ D$. If it had a channel extension with two identical outputs, encoding its input and decoding both outputs would give such an extension of $\widehat\Psi\circ\widehat\Phi$.

For a single channel, take the direct sum of two six-dimensional spaces and define
\begin{equation}
 \Theta\begin{pmatrix}A&B\\ C&D\end{pmatrix}
  =\begin{pmatrix}\widehat\Psi(D)&0\\0&\widehat\Phi(A)\end{pmatrix}.
 \label{eq:single}
\end{equation}
Measuring the block and applying the indicated PPT channel gives a trace-preserving PPT map. The square restricted to the first block implements $\widehat\Psi\circ\widehat\Phi$. A two-output extension of $\Theta^2$ would give one of this restriction by embedding the input and decoding both outputs locally. Thus $\Theta^2$ is not antidegradable.
\end{proof}

Theorem~\ref{th:channels} answers the antidegradability question posed on MathOverflow and also recorded in the QIQCOP Zoo and Physics Commons~\cite{MO,Zoo,PC99}. The example on $M_6$ meets the dimension limit of twelve in Physics Commons Problem~99. Titov~\cite{Titov} reports a two-output extension for the particular ten-dimensional composition of Ref.~\cite{OpenAI}. Our six-dimensional composition violates the extension condition by Eq.~\eqref{eq:dual}. A related question concerns a single channel for which both the channel and its complement are PPT. Such channels are entanglement breaking~\cite{BiPPT}.

By the key-breaking theorem of Das, B\"auml and Horodecki~\cite[Theorem~1]{DBH}, both compositions in Theorem~\ref{th:channels} have zero two-way secret-key capacity. To see this directly from Lemma~\ref{lem:cert}, write $\mathcal N=\widehat\Psi\circ\widehat\Phi$. Its normalized Choi state $\omega=\widehat R_d/d$ belongs to $\Z$ by Eq.~\eqref{eq:contract}. We use the local projection of Ref.~\cite[Lemma~S1]{DBH}. Given an input $\rho_{MA}$ with arbitrary memory $M$, the sender projects $A$ and the reference $A'$ of $\omega_{A'B}$ onto $\ket{\phi_d}=\ket{\Omega_d}/\sqrt d$. The unnormalized output is
\[
 {}_{AA'}\!\bra{\phi_d}(\rho_{MA}\otimes\omega_{A'B})\ket{\phi_d}_{AA'}
   =d^{-2}(\id_M\otimes\mathcal N)(\rho_{MA}).
\]
Each projection succeeds with probability $d^{-2}$ independently of the input. Replace each use in an adaptive $n$-use protocol by this projection with a fresh copy of $\omega$. Conditioned on all $n$ successes, the output is exactly that of the protocol. This branch has probability $d^{-2n}$ and defines a separable operation on $\omega^{\otimes n}$, including all intervening local operations and public discussion. The normalized output thus passes any private-state test of key dimension $k$ with probability at most $1/k$ by Eq.~\eqref{eq:priv}, however small the success probability. It cannot approach a private state for any $k\ge2$, which proves the capacity claim.

Corollary~\ref{cor:padding} settles the cases $d=6,7,8,9$ in the two-map part of Open Problem~S8 in Ref.~\cite[p.~39]{DBH} and the corresponding question in C12~\cite{C12}. The $5\to10\to5$ pair also answers the endpoint question in C12 for dimension five, since both ends have that dimension. The argument leaves common dimensions four and five undecided. In these dimensions Hughes~\cite{Hughes} gives examples of PPT channels whose squares have explicit separable Choi decompositions even though earlier sufficient tests are inconclusive. The example on $M_{12}$ concerns the stronger requirement of failure of antidegradability. It leaves the upper bound $\dtp\le10$ of Ref.~\cite{Correia} unchanged. Neither minimum in \petwo{} is determined.

\subsection{Entanglement swapping and the role of the support}

There is a direct interpretation of the construction in terms of entanglement swapping~\cite{Vienna}. For either pair of unnormalized Choi matrices $X_d,Y_d$, with $X_5=X$ and $Y_5=Y$, distribute two independent PPT states proportional to
\[
  (G\otimes I_s)X_d(G^\dagger\otimes I_s)
     \quad\text{and}\quad Y_d .
\]
The relay projects its two $s$-dimensional systems onto $\ket{\Omega_s}/\sqrt s$. By Eq.~\eqref{eq:contract} the conditional state of the endpoints is proportional to $(G\otimes I)R_d(G^\dagger\otimes I)$, which violates the Bell inequality. Here the relay announces success before the settings are chosen. The direct test of Theorem~\ref{th:main} requires no heralding.

The support of $R_d$ helps explain why familiar tests miss these examples. Cao~\cite[Theorem~1]{Cao} gives a sufficient criterion for a Bell violation on a finite block after local filtering. The criterion uses product vectors in the kernel together with the supports of conditional states. Cao applies it to the rank-45 composition on $\C^6\otimes\C^{10}$ in Ref.~\cite[Theorem~9.7]{Kuprel}. In our examples even the complete list of zero-probability events is compatible with a separable state.

Indeed, $R_d$ and the separable state $\Pi_d/[d(d-1)]$ have the same support. By Eq.~\eqref{eq:Rsupport} and the range calculation in Sec.~\ref{sec:inc6}, there are constants $c,C>0$ such that
\[
 c^n\Pi_d^{\otimes n}\preceq R_d^{\otimes n}\preceq C^n\Pi_d^{\otimes n}
 \qquad(n\ge1).
\]
The inequalities survive any positive map. After any separable operation the two outputs still have identical supports, and the same is true of their unnormalized conditional states for either party. In particular every zero event for one output is a zero event for the other. If Cao's exact criterion held after such preprocessing, it would therefore hold for a separable state. This is impossible. The argument includes the filtered operator $Z$ of Eq.~\eqref{eq:F}. Theorem~9.1 of Ref.~\cite{Kuprel} also rules out detection of these PPT compositions by filtered realignment on any finite block. We make no such realignment claim for the NPT states.

\subsection{A counting bound for the two incidence designs}

The two constructions use different intermediate dimensions. A simple counting argument explains this difference under the intersection assumptions common to both designs.

\begin{lemma}\label{lem:count}
Let $n,m\ge2$ and let $T_i\subseteq\{1,\ldots,m\}$ for $1\le i\le n$. Set $U_a=\{i:a\notin T_i\}$ for $1\le a\le m$. Suppose that $T_i\cap T_j\ne\varnothing$ for $i\ne j$ and $U_a\cap U_b\ne\varnothing$ for $a\ne b$. Then $n\ge5$. Moreover, $m\ge10$ for $n=5$, and $m\ge6$ for $n=6$.
\end{lemma}
\begin{proof}
Every pair of outer labels belongs to some complement $U_a^c$. If $|U_b|\le2$, take a pair containing $U_b$. The corresponding $U_a$ would be disjoint from the nonempty set $U_b$, a contradiction. Each complement thus has size at most $n-3$. This excludes $n\le4$ and requires ten complements for $n=5$. For $n=6$, each outer label must occur in at least three complements to meet all five other labels. Counting incidences gives $3m\ge18$.
\end{proof}

For $n=5$, take $T_i=\{e\in\mathcal E:i\in e\}$, so $U_e^c=e$. For $n=6$ use Eq.~\eqref{eq:triples}. Both designs attain the respective bounds. A nearly pure conditional state alone does not imply the two intersection assumptions, so the lemma gives no general lower bound on $\dcp$.

\section{Discussion}

The PPT state $\sigma$ and the NPT states $\rho_t$ in Theorem~\ref{th:main} all violate the same Bell inequality and all have zero distillable key. There is nevertheless an operational distinction between them. Lemma~\ref{lem:cert} rules out key distillation even if the parties supplement their copies with any other state in $\Z$. Allowing an arbitrary auxiliary PPT state can change what is possible in entanglement distillation~\cite{VW,DBH}.

In fact, the negative direction in Eq.~\eqref{eq:negative} gives an explicit local filter $G=P+(a/b)Q=P+(65/323)Q$. Since $(I\otimes G^T)\Omega=av$ and $\swap^\Gamma=[\Omega]$,
\begin{equation}
 \tr\!\left[\swap(I\otimes G)\rho_t(I\otimes G)^\dagger\right]
 =a^2\bra v\rho_t^\Gamma\ket v<0 .
 \label{eq:activate}
\end{equation}
By Theorem~S9 of Das, B\"auml and Horodecki~\cite{DBH}, their PPT activator $\eta_5$ gives $\ED(\rho_t\otimes\eta_5)>0$ for $t>0$. For $\sigma$, the product $\sigma\otimes\eta$ remains PPT and hence has zero distillable entanglement for every PPT state $\eta$. This comparison concerns entanglement distillation and makes no assumption about $\KD(\eta_5)$.

The Bell scores in Table~\ref{tab:values} cannot by themselves certify NPT. With the same measurements, $\sigma$ scores higher and $I_{25}/25$ scores $-4/5$. Their PPT mixtures therefore reproduce either score. Can a state with zero distillable key exceed the supremum of a Bell functional over all PPT states, allowing arbitrary finite dimensions and measurements? Such a violation would certify NPT directly from the correlations.

Can one realize all three properties of Theorem~\ref{th:main}\,\textup{(ii)} with two qutrits or two four-level systems? More generally, does $\Z$ contain a state whose Bell violation is large enough for an experiment? In dimension five, improving the joint noise tolerance beyond the optimum in Sec.~\ref{sec:noise} will require changing more than $t$.

Can the intermediate dimension in the first pair of Theorem~\ref{th:channels} be reduced to five while retaining a Bell violation? Lemma~\ref{lem:count} rules this out under the two intersection assumptions.

\section*{Acknowledgements}
The authors acknowledge support from the European Union through the CHIST-ERA MoDIC project and from the Hungarian National Research, Development and Innovation Office (NKFIH) under Grant Nos.\ 2023-1.2.1-ERA\_NET-2023-00009, K145927 and NKKP~ADVANCED~155127.

\section*{Use of AI tools}
The authors formulated the problem, guided the search in low dimensions, and selected the final construction. ChatGPT (Astra 6.3) conducted the literature search and developed the explicit states, channels, and proofs. It also wrote and ran the verification programs, drafted the manuscript, and revised it in response to the authors' feedback. Claude reviewed an earlier draft.

\appendix
\section{Positivity of the two incidence matrices}\label{app:positive}

We prove Lemma~\ref{lem:psd}. Both matrices are real symmetric, so real test vectors suffice.

\subsection{The matrix \texorpdfstring{$X$}{X}}

Label an active coordinate $(i,\{i,j\})$ by $(i,j)$, $i\ne j$. Let $S_0$ reverse the two labels, and define $(Uz)_{ij}=z_i$. Then
\[
 X=D-\gamma UU^T,\qquad
 D=LI+S_0,\qquad \gamma=L/4-(1+\delta)/16.
\]
We have $D\succ0$ and $D^{-1}=(LI-S_0)/(L^2-1)$. Since $U^TU=4I$ and $U^TS_0U=J_5-I$,
\[
 U^TD^{-1}U=\frac{(4L+1)I-J_5}{L^2-1}.
\]
The largest eigenvalue has multiplicity four. Its product with $\gamma$ is one, by $(4L+1)\delta=15$. Congruence by $D^{-1/2}$ proves positivity and gives nullity four on the 20 active coordinates.

\subsection{The matrix \texorpdfstring{$Y$}{Y}}

Write an active coordinate as $(e,j)$, where $e=\{p,q\}$ and $j\notin e$. The constant vector has eigenvalue $1/3+4c+\ell>0$. We next give two families of pairs of columns. For $z\in\mathbb R^5$ with $\sum_i z_i=0$, let the row of $Z_z$ at $(e,j)$ be
\begin{equation}
 \big(z_p+z_q,\ 3z_j+z_p+z_q\big).
\end{equation}
For a real symmetric hollow matrix $m$ with zero row sums, let the corresponding row of $U_m$ be
\begin{equation}
 \big(m_{pq},\ 3(m_{jp}+m_{jq})+2m_{pq}\big).
\end{equation}

The constant subspace and the spans of the two families are mutually orthogonal and invariant under $Y$. Here are details of the reduction. Each second column sums to zero over the three allowed $j$ for every $e$. Inner products between the families are sums of multiples of $z_i m_{pq}$. By permutation symmetry the coefficients depend only on whether $i\in\{p,q\}$. Both sums vanish by the row constraints. The same argument gives orthogonality to the constant vector. For invariance, fix $(e,j)$. Permutations fixing it have three orbits on vertices, namely $e$, $\{j\}$ and the remaining pair. Their $z$-sums reduce to $z_p+z_q$ and $z_j$. On edges the five orbit sums reduce to $m_{pq}$ and $m_{jp}+m_{jq}$ by the zero row sums. Applying $Y$ to either family therefore stays in its span.

Set $h_1=1+2c-2\ell$, $h_2=1-4c+\ell$ and
\[
 a_1=3M+c+2\ell+9u,\qquad a_2=3M+5c/2-\ell-9u/2 .
\]
Summing Eq.~\eqref{eq:Y} over equal, adjacent and disjoint pairs gives
\begin{align}
 Z_z^TYZ_z&=\|z\|^2
  \begin{pmatrix}3h_1&-15(2c+\ell)\\-15(2c+\ell)&15a_1\end{pmatrix},\label{eq:Y1}\\
 U_m^TYU_m&=\left(\sum_{p<q}m_{pq}^2\right)
  \begin{pmatrix}h_2&8(\ell-c)\\8(\ell-c)&8a_2\end{pmatrix}.
 \label{eq:Y2}
\end{align}
For two different inputs replace the squared norm by the corresponding inner product. Indeed, invariant bilinear forms on the vertex labels have coefficients depending only on equality. On the edges they depend only on the intersection size. With zero row sums, the ordered sums over adjacent and disjoint edges equal $-2$ and $1$ times the sum over equal edges, respectively. Thus one may check the matrices with $z=(1,-1,0,0,0)$ and with $m_{12}=m_{34}=1$, $m_{13}=m_{24}=-1$ and all other upper-triangular entries zero.

Here $h_1=169/(5\cdot10^8)$ and $h_2=283/(2\cdot10^9)$. The two determinant tests reduce to
\begin{align}
 h_1a_1-5(2c+\ell)^2&=\frac{1675994524823}{4\cdot10^{18}}>0,\\
 h_2a_2-8(c-\ell)^2&=\frac{7002998187661}{8\cdot10^{18}}>0 .
\end{align}
It remains to control the orthogonal complement. Constants and the first columns above span all functions of $e$. Their dimensions are $1,4,5$, since the five edge row-sum constraints are independent. Every remaining vector $v$ thus obeys $\sum_{j\notin e}v_{ej}=0$ for each $e$. The equal-pair blocks contribute $M\|v\|^2$. The disjoint-pair term is $\ell$ times a permutation matrix and contributes at least $-\ell\|v\|^2$.

For adjacent pairs $e,g$, write $\{j,l\}$ for the complement of $e\cup g$. For fixed $j<l$ put $s_e=v_{ej}+v_{el}$, $d_e=v_{ej}-v_{el}$ for the three pairs $e$ disjoint from $\{j,l\}$. The adjacent-pair contribution for these $j,l$ is
\[
 \frac c2\left[\left(\sum_e s_e\right)^2-\sum_e s_e^2\right]
 +\frac u2\left[\left(\sum_e d_e\right)^2-\sum_e d_e^2\right].
\]
For each zero-sum triple, the three squared pair sums add to its squared norm. The three squared differences add to three times that norm. Dropping the positive squares therefore gives
\[
 v^TYv\ge\big[M-(3u+c)/2-\ell\big]\|v\|^2>0
\]
for $v\ne0$. This proves positive definiteness on all 30 active coordinates.

\section{A short proof of the zero-key criterion}\label{app:key}

We prove Lemma~\ref{lem:cert} in the form needed here, following Blakaj \emph{et al.}~\cite[Proposition~4.3 and Theorems~5.1--5.2]{Blakaj}. The key estimate is independent of the dimension of any ancillary registers.

\paragraph{One certified output.}
Let $\omega=\cC(\ket\chi\bra\chi)=\cS(\ket\chi\bra\chi)$ under the hypotheses of Eq.~\eqref{eq:cert}, with $\cC=\mathcal L\otimes\mathcal M$. Each party's output contains a key register of dimension $k$ and a shield register. Write $\omega_{ii,jj}=\bra{ii}\omega\ket{jj}$ for a shield operator, $D_{ij}=\ket{ij}\bra{ij}\otimes I$ and $p_{ij}=\tr(D_{ij}\omega)$. We claim that
\[
 \|\omega_{ii,jj}\|_1\le\sqrt{p_{ij}p_{ji}} .
\]
For $i=j$ this is equality. For $i\ne j$ let $W$ be any contraction on the joint shield and set $G=\ket{ii}\bra{jj}\otimes W$. The two block matrices with diagonal $D_{ii},D_{jj}$ and upper right block $\pm G$ are positive. Denote them by $B_\pm$. Put
\[
 H_{kl}=\cC^*(D_{kl}),\qquad \Delta_k=(\cC-\cS)^*(D_{kk}),\qquad V=\cS^*(G).
\]
Apply $\cC^*$ to the blocks of $B_+$ and $(\cC-\cS)^*$ to those of $B_-$, then add. Separately apply $(\cS\circ\mathsf T)^*$ to $B_+$, transpose the entire result and exchange the two block indices. Complete positivity gives
\[
 \begin{pmatrix}H_{ii}+\Delta_i&V\\ V^\dagger&H_{jj}+\Delta_j\end{pmatrix}\succeq0,\qquad
 \begin{pmatrix}H_{jj}-\Delta_j&V\\ V^\dagger&H_{ii}-\Delta_i\end{pmatrix}\succeq0 .
\]

Write $A_0,A_1$ for the upper left blocks and $B_0,B_1$ for the lower right blocks in these two matrices. Let $G_0=A_0\#A_1$ and $G_1=B_0\#B_1$, where
\[
 A\#B=A^{1/2}(A^{-1/2}BA^{-1/2})^{1/2}A^{1/2}
\]
is the operator geometric mean for positive definite $A,B$. For positive semidefinite inputs we use continuity from above~\cite{KA},
\[
 A\#B=\lim_{\epsilon\downarrow0}(A+\epsilon I)\#(B+\epsilon I).
\]
The matrix with diagonal $G_0,G_1$ and upper right block $V$ remains positive. Indeed, the Schur inequalities $A_l\succeq V B_l^{-1}V^\dagger$ give
\[
 A_0\#A_1\succeq (VB_0^{-1}V^\dagger)\#(VB_1^{-1}V^\dagger)
 \succeq V(B_0\#B_1)^{-1}V^\dagger
\]
by monotonicity and the transformer inequality. For singular blocks, we add $\epsilon I$ to the four diagonal blocks, apply the Schur argument and take the decreasing limit of the two means in the resulting positive block matrix.

By symmetry and superadditivity,
\[
 G_0+G_1\preceq(A_0+B_1)\#(A_1+B_0)
 =2(H_{ii}\#H_{jj})=2(H_{ij}\#H_{ji}).
\]
The last equality uses the product form $H_{ij}=H_i^A\otimes H_j^B$ and multiplicativity of $\#$ on tensor products. The latter follows from the formula for positive definite inputs by regularizing each tensor factor and using continuity from above. With $\langle X\rangle=\bra\chi X\ket\chi$ this yields
\begin{align*}
 |\tr(\omega G)|=|\langle V\rangle|
 &\le\sqrt{\langle G_0\rangle\langle G_1\rangle}
 \le\tfrac12\langle G_0+G_1\rangle\\
 &\le\langle H_{ij}\#H_{ji}\rangle
 \le\sqrt{p_{ij}p_{ji}} .
\end{align*}
The last step applies the transformer inequality to the column $\chi$. Taking the supremum over $W$ gives $\|\omega_{jj,ii}\|_1=\|\omega_{ii,jj}\|_1\le\sqrt{p_{ij}p_{ji}}$.

\paragraph{Private-state tests.}
For shield unitaries $U_i$, the test for the corresponding private state has projector
\[
 \Pi_k^{\rm priv}=\frac1k\sum_{i,j=1}^k
 \ket{ii}\bra{jj}\otimes U_i U_j^\dagger .
\]
Each nonzero block has operator norm $1/k$. Hence
\begin{equation}
 \tr(\Pi_k^{\rm priv}\omega)
 \le\frac1k\sum_{i,j}\sqrt{p_{ij}p_{ji}}
 \le\frac1{2k}\sum_{i,j}(p_{ij}+p_{ji})
 =\frac{\tr\omega}{k}.
 \label{eq:priv}
\end{equation}

\paragraph{Arbitrarily many copies and two-way protocols.}
For two certified outputs, take the product input and the tensor products of the respective maps, regrouping Alice's and Bob's registers. For either sign,
\begin{align*}
 2(\cC_1\otimes\cC_2\pm\cS_1\otimes\cS_2)
 &= (\cC_1+\cS_1)\otimes(\cC_2\pm\cS_2)\\
 &\quad+(\cC_1-\cS_1)\otimes(\cC_2\mp\cS_2).
\end{align*}
This is where complete positivity of $\cC+\cS$ enters. The other conditions in Eq.~\eqref{eq:cert} tensorize directly. Postcomposing both $\cC$ and $\cS$ with any product Kraus branch of a separable operation preserves the certificate. Expanding mixtures and adding the branches thus gives a convex combination of certified outputs after normalization. This proves both closure properties.

Equation~\eqref{eq:priv} holds by linearity for every such sum, including any successful branch of a two-way protocol on any number of copies. It persists under limits by continuity. The target private state passes its own test with probability one, so the trace distance of a normalized output from the target is at least $1-1/k$. The equivalence of key distillation and private-state distillation~\cite{Private} now gives $\KD=0$.

\section{Exact checks and reproducibility}\label{app:check}

\paragraph{The five-dimensional states.}
The files \texttt{rho5\_t1.txt} and \texttt{rho5\_t2.txt} give Eq.~\eqref{eq:rho} at the two values in Eq.~\eqref{eq:choices}. The first line contains the two matrix dimensions and a common denominator. The other lines contain integer numerators in the order $\ket{11},\ket{12},\ldots,\ket{55}$. The scripts start the indices at zero. The script \texttt{check5.py} reconstructs both matrices and tests positivity by exact Schur elimination. At a zero pivot the remaining pivot row must vanish.

Starting from the integer matrices alone, \texttt{events5.py} checks the 320 deterministic assignments, all 70 probabilities for the ten pairs of settings, both no-signalling conditions and Eqs.~\eqref{eq:negative} and~\eqref{eq:score}. It produces \texttt{events\_t1.tsv} and \texttt{events\_t2.tsv}. The script \texttt{robustness.py} checks the two-dimensional reduction, brackets the roots in Sec.~\ref{sec:noise} by rational intervals and verifies the statistical estimates and Eq.~\eqref{eq:activate}. Floating-point diagonalization of a rounded matrix is unreliable at this scale. The script \texttt{check\_followups.py} verifies the bounds in Proposition~\ref{prop:ball}, the affine rank of the measurement map, the score in Eq.~\eqref{eq:g5} and the ranks of the normalization matrices in Eq.~\eqref{eq:defHK}.

\paragraph{The external Werner certificate.}
The ingredient from Ref.~\cite{Faisal} is the dimension-five certificate in \texttt{code/certificates/d5.json} of the \href{https://arxiv.org/src/2611.34921v2}{version 2 source archive}. The file is external to our source package. The script \texttt{get\_data.py} extracts it and checks its SHA-256 digest,
\begin{center}
\small\ttfamily 128f73d9f6990e961e6b2acf99dc1377bf3e55bf192174396aa299455bf734d5
\end{center}
\noindent Our scripts verify this input independently of the code in that archive. The representation of $U(5)$ of type $(2,2)$ has dimension 50. For $A$ the partial trace over the last three tensor factors on this subspace, the two local maps are
\[
 \cL(X)=\tfrac27\tr(X)I-\tfrac37 A(X)^T,\qquad
 \cM(X)=\tfrac{17}{165}\tr(X)I+\tfrac{16}{33}A(X).
\]
The script \texttt{werner\_transfer.py} checks the two Choi forms of order 250. It also checks the output on the unnormalized maximally entangled vector of squared norm 50. The output is $(23I-5\swap)/11$, giving Eq.~\eqref{eq:werner} after normalization.

The script \texttt{direct\_q.py} uses the highest-weight forms of the auxiliary operator supplied in the same data file. It reconstructs the invariant operator on weight spaces by intertwining the raising operators. With the two inputs first, the underlying action is the restriction of $U^{\otimes4}\otimes\bar U^{\otimes4}\otimes U\otimes U$. There are 20 nonempty highest-weight spaces, with multiplicities at most eight. Including irrep dimensions gives $50^2\cdot5^2=62500$. The partial transpose on both inputs returns to this representation after interchanging the two input spaces. One can thus test all three positivity conditions on the small multiplicity spaces.

The exact checks give $J+D\succ0$, $D^{\Gamma_{\rm in}}\succ0$ and $J-D\succeq0$ with nullity 25. The nullspace contains the input vector tensored with the entire output space. This verifies the matching condition in Eq.~\eqref{eq:cert}. The ancillary notes specify the basis conventions and the hash of the external data.

\paragraph{Rational channel matrices.}
The script \texttt{check6.py} verifies Eqs.~\eqref{eq:XY6}--\eqref{eq:g6}. The square roots in Eq.~\eqref{eq:TP} can also be avoided with a small change of $L,M$ in the six-dimensional construction. Keep $\delta,\epsilon$ fixed and put
\[
 r_0=1+10^{-9},\quad s_0=1+1/8700,\quad
 h_0=\frac{6}{r_0^2-1},\quad y=1+h_0,\quad
 k_0=\frac{6y}{s_0^2-1},\quad x=1+\frac{k_0-\delta}{h_0}.
\]
Take $L=(x-(1+\delta)/3)/2$ and $M=(y-(1+\epsilon)/3)/2$. The two Schur tests still hold and $1+\epsilon-449[\delta+\epsilon(x-1)]>0$. Now Eq.~\eqref{eq:HK} gives
\[
 K_\Psi=h_0(Q+r_0P)^2,\qquad K=k_0(Q+s_0P)^2 .
\]
Scalar square roots cancel in the congruences. The resulting Choi matrices and the dual witness are rational. The script \texttt{antidegradable6.py} checks trace preservation, the composite Choi matrix and the positive decomposition in Eq.~\eqref{eq:dual}. The four rational matrices supplied with the paper allow a separate check that does not use this decomposition. The script \texttt{check\_dual.py} verifies both Choi matrices and their composition entry by entry. Their ranks are $18,18,30$, respectively. Exact Schur elimination on the full $216\times216$ matrix $W_{AB}+W_{AB'}$ gives positivity and rank $120$. The expectation of $W$ is approximately $-0.003934855$ on the trace-six Choi matrix and $-0.000655809$ on the normalized Choi state.


\begin{thebibliography}{99}
\raggedright
\small
\setlength{\itemsep}{3.5pt plus 1pt minus 1pt}
\bibitem{Bell} J.~S.~Bell, On the Einstein Podolsky Rosen paradox, Physics Physique Fizika \textbf{1}, 195--200 (1964), \href{https://doi.org/10.1103/PhysicsPhysiqueFizika.1.195}{doi:10.1103/PhysicsPhysiqueFizika.1.195}.

\bibitem{Brunner} N.~Brunner, D.~Cavalcanti, S.~Pironio, V.~Scarani and S.~Wehner, Bell nonlocality, Rev.\ Mod.\ Phys.\ \textbf{86}, 419 (2014), \arx{1303.2849}.

\bibitem{SE1} Open Quantum Problems, \emph{Bell-nonlocal states with zero distillable key}, proposed problem \seone{} in \href{https://openquantumproblems.com/new-problems\#SE1}{New problems suggested by AI}, accessed 2 January 2027.

\bibitem{Dur} W.~D\"ur, Multipartite bound entangled states that violate Bell's inequality, Phys.\ Rev.\ Lett.\ \textbf{87}, 230402 (2001), \arx{quant-ph/0107050}.

\bibitem{VB} T.~V\'ertesi and N.~Brunner, Disproving the Peres conjecture by showing Bell nonlocality from bound entanglement, Nat.\ Commun.\ \textbf{5}, 5297 (2014), \arx{1405.4502}.

\bibitem{Peres} A.~Peres, All the Bell inequalities, Found.\ Phys.\ \textbf{29}, 589 (1999), \arx{quant-ph/9807017}.

\bibitem{YuOh} S.~Yu and C.~H.~Oh, Family of nonlocal bound entangled states, Phys.\ Rev.\ A \textbf{95}, 032111 (2017), \arx{1509.08991}.

\bibitem{PV} K.~F.~P\'al and T.~V\'ertesi, Family of Bell inequalities violated by higher-dimensional bound entangled states, Phys.\ Rev.\ A \textbf{96}, 022123 (2017), \arx{1704.08600}.

\bibitem{SB} G.~Singh and M.~Banik, \emph{On the structure of low-rank PPT entangled states violating Peres conjecture}, \arx{2610.19905} (2026).

\bibitem{HHH} M.~Horodecki, P.~Horodecki and R.~Horodecki, Mixed-state entanglement and distillation: Is there a \textquotedblleft bound\textquotedblright{} entanglement in nature?, Phys.\ Rev.\ Lett.\ \textbf{80}, 5239 (1998), \arx{quant-ph/9801069}.

\bibitem{HHHO} K.~Horodecki, M.~Horodecki, P.~Horodecki and J.~Oppenheim, Secure key from bound entanglement, Phys.\ Rev.\ Lett.\ \textbf{94}, 160502 (2005), \arx{quant-ph/0309110}.

\bibitem{Private} K.~Horodecki, M.~Horodecki, P.~Horodecki and J.~Oppenheim, General paradigm for distilling classical key from quantum states, IEEE Trans.\ Inf.\ Theory \textbf{55}, 1898 (2009), \arx{quant-ph/0506189}.

\bibitem{AFL} R.~Arnon-Friedman and F.~Leditzky, Upper bounds on device-independent quantum key distribution rates and a revised Peres conjecture, IEEE Trans.\ Inf.\ Theory \textbf{67}, 6606 (2021), \arx{2005.12325}.

\bibitem{Vertesi} T.~V\'ertesi, \emph{Device-independent quantum key distribution from bound entanglement}, \hx{2612.10648v1}, 28 December 2026, \arx{2612.50674}.

\bibitem{AH} R.~Augusiak and P.~Horodecki, Bound entanglement maximally violating Bell inequalities: Quantum entanglement is not fully equivalent to cryptographic security, Phys.\ Rev.\ A \textbf{74}, 010305(R) (2006), \arx{quant-ph/0405187}.

\bibitem{ACPA} R.~Augusiak, D.~Cavalcanti, G.~Prettico and A.~Ac\'in, Perfect quantum privacy implies nonlocality, Phys.\ Rev.\ Lett.\ \textbf{104}, 230401 (2010), \arx{0911.3274}.

\bibitem{Farkas} M.~Farkas, M.~Balanz\'o-Juand\'o, K.~{\L}ukanowski, J.~Ko{\l}ody\'nski and A.~Ac\'in, Bell nonlocality is not sufficient for the security of standard device-independent quantum key distribution protocols, Phys.\ Rev.\ Lett.\ \textbf{127}, 050503 (2021), \arx{2103.02639}.

\bibitem{ZhangKey} Y.-X.~Zhang and J.-L.~Chen, \emph{Bell nonlocality without distillable secret key}, version 3, 16 December 2026, \zen{25298869}. The first version by Y.-X.~Zhang appeared on 13 December 2026, \zen{25155795}.

\bibitem{Masanes} Ll.~Masanes, Asymptotic violation of Bell inequalities and distillability, Phys.\ Rev.\ Lett.\ \textbf{97}, 050503 (2006), \arx{quant-ph/0512153}.

\bibitem{OpenAI} OpenAI, \href{https://github.com/openai/math/blob/main/preprints/Entanglement-with-zero-distillable-secret-key-in-local-dimension-ten-September-27-2026/paper.pdf}{\emph{Entanglement with zero distillable secret key in local dimension ten}}, OpenAI Math Release, manuscript dated 27 September 2026.

\bibitem{Faisal} I.~Faisal, \emph{Bound entanglement with negative partial transpose exists in every local dimension at least three}, \arx{2611.34921v2} (2026), \href{https://arxiv.org/src/2611.34921v2}{source and certificates}.

\bibitem{Gao} L.~Y.~Gao, \emph{NPT entanglement with zero distillable secret key: Exact Werner certificates and a shield-independent converse}, preprint, 29 November 2026, \zen{24663540}.

\bibitem{Blakaj} V.~Blakaj, K.~Horodecki, S.~Poszwa, T.~Theurer and M.~Winczewski, \emph{NPT states with zero distillable secret key and the relative entropy of secrecy}, \arx{2611.37775v2} (2026).

\bibitem{JL} N.~Johnston and B.~Lovitz, \emph{Entangled states that remain undistillable under every global unitary}, \arx{2612.34897} (2026).

\bibitem{Jung} H.~C.~Jung, \emph{Sharper eigenvalue-ratio thresholds and dual-cone ceilings for absolutely undistillable NPT states}, version 1.0.4, 1 January 2027, \zen{25843003}.

\bibitem{Barizien} V.~Barizien, N.~Brunner, E.~Donnadieu and P.~Sekatski, \emph{All distillable states are multi-copy Bell nonlocal}, \arx{2612.24527} (2026).

\bibitem{ZWC} Y.-X.~Zhang, P.~Wang and J.-L.~Chen, \emph{Distillability implies many-copy Bell nonlocality}, \arx{2612.26335} (2026).

\bibitem{Huff} L.~Huff, \emph{Quantum pseudo-telepathy with bound entanglement}, \hx{2612.02235v1}, 15 December 2026.

\bibitem{Petkov} S.~Petkov, \emph{Perfect play with 68 copies of a bound-entangled two-qutrit state}, \hx{2612.05293v1}, 21 December 2026.

\bibitem{Kuprel} B.~Kuprel, \href{https://github.com/Kuprel/oqm-n12/blob/ee77490c0a9a9b4aed3fb3ea122fc3dbaec55ff0/N12.tex}{\emph{Many-copy Bell nonlocality from the realignment criterion}}, revised 23 December 2026. See also \href{https://github.com/jpbruneton/open_quantum_problems/issues/189}{Open Quantum Problems, issue 189}.

\bibitem{Pironio} S.~Pironio, All Clauser--Horne--Shimony--Holt polytopes, J.\ Phys.\ A: Math.\ Theor.\ \textbf{47}, 424020 (2014), \href{https://doi.org/10.1088/1751-8113/47/42/424020}{doi:10.1088/1751-8113/47/42/424020}, \arx{1402.6914}.

\bibitem{BTH} V.~Blakaj, T.~Theurer and K.~Horodecki, \emph{Secret key cannot be repeated through jointly undistillable states}, \arx{2611.37916} (2026).

\bibitem{TDS} B.~M.~Terhal, A.~C.~Doherty and D.~Schwab, Symmetric extensions of quantum states and local hidden variable theories, Phys.\ Rev.\ Lett.\ \textbf{90}, 157903 (2003), \href{https://doi.org/10.1103/PhysRevLett.90.157903}{doi:10.1103/PhysRevLett.90.157903}, \arx{quant-ph/0210053}.

\bibitem{IIS} Is It Solved?, \href{https://isitsolved.com/open/IIS-O-0226}{\emph{Is every Bell-nonlocal correlation useful for DIQKD?}}, problem IIS-O-0226, accessed 2 January 2027.

\bibitem{Camalet} S.~Camalet, Quantifying nonlocality as a resource for device-independent quantum key distribution, Phys.\ Rev.\ A \textbf{102}, 012617 (2020), \arx{1912.01886}.

\bibitem{GB} L.~Gurvits and H.~Barnum, Largest separable balls around the maximally mixed bipartite quantum state, Phys.\ Rev.\ A \textbf{66}, 062311 (2002), \arx{quant-ph/0204159}.

\bibitem{HSR} M.~Horodecki, P.~W.~Shor and M.~B.~Ruskai, Entanglement breaking channels, Rev.\ Math.\ Phys.\ \textbf{15}, 629 (2003), \arx{quant-ph/0302031}.

\bibitem{PE2} Open Quantum Problems, \emph{Smallest dimension at which PPT-squared fails}, proposed problem \petwo{}, accessed 2 January 2027.

\bibitem{Correia} T.~Correia, \emph{A rational IPT quantum channel in dimension 10 with entanglement-breaking index three over both real and complex scalars}, preprint, 29 December 2026, \zen{25769364}.

\bibitem{Tomar} T.~S.~Tomar, \emph{On the minimal dimension of range-criterion counterexamples to the PPT$^2$ conjecture}, \hx{2611.00387v2}, \zen{25668628} (2026).

\bibitem{CF} T.~Correia and I.~Faisal, \emph{Disproving the PPT$^k$ conjecture for every $k$: No fixed power breaks entanglement for all PPT channels}, \arx{2612.27195} (2026).

\bibitem{C12} Open Quantum Problems, \href{https://openquantumproblems.com/p/C12}{\emph{PPT-squared conjecture}}, problem C12, including the question on endpoint dimensions, accessed 2 January 2027.

\bibitem{Henry} K.~Henry, \emph{A dimension-6-to-10 asymmetric Hodge--wedge PPT$^2$ counterexample with tight rank 45/60 and an elementary plane-curve proof}, version 1.0, 8 December 2026, \zen{24964138}.

\bibitem{Myhr} G.~O.~Myhr and N.~L\"utkenhaus, Spectrum conditions for symmetric extendible states, Phys.\ Rev.\ A \textbf{79}, 062307 (2009), \arx{0812.3667}.

\bibitem{Soga} Y.~Soga, \href{https://github.com/OpenRSI-Foundation/physics-commons/issues/462}{\emph{A finite sharing bound from product kernels and exact two-qutrit limits}}, Physics Commons, contribution 462 to problem 99, 10 December 2026.

\bibitem{Titov} D.~Titov, \href{https://github.com/DTitovAI/physics-commons-research/blob/c6709cfd76b7b30ca2cbd35540ae6a86efcd1d01/problem-99-ten-dimensional/proof.md}{\emph{A certified two-receiver extension for the exact dimension-ten entangled PPT composition}}, Physics Commons, \href{https://github.com/OpenRSI-Foundation/physics-commons/issues/509}{contribution 509 to problem 99}, 11 December 2026.

\bibitem{CMW} M.~Christandl, A.~M\"uller-Hermes and M.~M.~Wolf, When do composed maps become entanglement breaking?, Ann.\ Henri Poincar\'e \textbf{20}, 2295 (2019), \arx{1807.01266}.

\bibitem{CYT} L.~Chen, Y.~Yang and W.~Tang, Positive-partial-transpose square conjecture for $n=3$, Phys.\ Rev.\ A \textbf{99}, 012337 (2019), \arx{1807.03636}.

\bibitem{MO} Mario, \href{https://mathoverflow.net/q/512916}{\emph{Is it known whether the composition of two PPT channels is always antidegradable?}}, MathOverflow question 512916, 5 July 2026.

\bibitem{Zoo} QIQCOP Zoo, \href{https://qiqc-op.com/problem/op_f730044d00c02b32/}{\emph{Antidegradability after two PPT channels}}, accessed 2 January 2027.

\bibitem{PC99} Physics Commons, \href{https://openrsi.foundation/openrsi-physics/tasks/frontier-ppt2-antidegradable/}{\emph{Can two PPT channels compose to a non-antidegradable channel?}}, problem 99, OpenRSI Foundation, accessed 2 January 2027.

\bibitem{BiPPT} A.~M\"uller-Hermes and S.~Singh, \emph{Bi-PPT channels are entanglement breaking}, \arx{2204.01685} (2022).

\bibitem{DBH} S.~Das, S.~B\"auml and K.~Horodecki, \emph{The composition of any two PPT channels is key breaking}, \arx{2612.02372} (2026).

\bibitem{Hughes} T.~B.~Hughes, \emph{Envelope matrices and PPT-squared criteria for DOC channels}, version 9, 2 January 2027, \zen{25888228}.

\bibitem{Vienna} Open Quantum Problems, IQOQI Vienna, \href{https://oqp.iqoqi.oeaw.ac.at/the-ppt-squared-conjecture}{\emph{The PPT-squared conjecture}}, Problem 38, attributed to M.~Christandl.

\bibitem{Cao} H.~Cao (gitchw), \href{https://github.com/gitchw/physics-commons-contributions/blob/a0a107dcbba0e5e2c643b562c571f3c066456959/pc8562/proof.md}{\emph{Bell violation from product zeros on conditional supports}}, Physics Commons, \href{https://openrsi.foundation/openrsi-physics/commons/r/PCR-15989/}{PCR-15989}, 31 December 2026.

\bibitem{VW} K.~G.~H.~Vollbrecht and M.~M.~Wolf, Activating distillation with an infinitesimal amount of bound entanglement, Phys.\ Rev.\ Lett.\ \textbf{88}, 247901 (2002), \arx{quant-ph/0201103}.

\bibitem{KA} F.~Kubo and T.~Ando, Means of positive linear operators, Math.\ Ann.\ \textbf{246}, 205--224 (1980), \href{https://doi.org/10.1007/BF01371042}{doi:10.1007/BF01371042}.
\end{thebibliography}
\end{document}